\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Strongly Connected Components, Condensation DAGs, Topological Ordering, and Verified Kosaraju SCC Extraction in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 27, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{DigraphSCC.lean}, namespace \texttt{DigraphSCC}, 2{,}570 lines, 120{,}028 bytes) establishing the structural and algorithmic theory of strongly connected components (SCCs), condensation directed acyclic graphs (DAGs), and topological ordering on finite directed graphs over $\mathrm{Fin}\,n$. Working solely over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{admit}s, no \texttt{native\_decide}, no \texttt{unsafe}, and no custom axioms---we machine-check: (i)~finite digraphs with decidable Boolean adjacency, graph transpose $G^T$, reflexive-transitive and strict reachability, reachability avoiding forbidden vertex sets, and a cycle-excision bound showing every reachable pair is connected by a walk of length strictly less than~$n$; (ii)~mutual reachability as an equivalence relation, SCC classes as the quotient $\mathrm{Quotient}(G.\mathrm{sccSetoid})$, exact partition properties (nonemptiness, coverage, disjointness, maximality, uniqueness, and transpose invariance), and canonical minimum-vertex representatives; (iii)~the condensation digraph on SCCs, its exact reachability correspondence with $G$, strict condensation acyclicity (DAG), and a representative condensation digraph \texttt{condRepGraph} on $\mathrm{Fin}\,n$; (iv)~source and sink existence in any nonempty subset of a finite DAG via a self-contained pigeonhole principle, the exact characterization that a finite digraph is a DAG if and only if it admits a bijective topological ordering, edge/reachability monotonicity, condensation topological ordering for \emph{every} finite digraph, and universal existence of source and sink SCCs; and (v)~a fully computable, purely structurally recursive implementation of Kosaraju's two-pass depth-first search (\texttt{kosarajuSCCs}), proving that it outputs nonempty, duplicate-free, pairwise-disjoint SCC blocks in exact bijection with the quotient $G.\mathrm{SCC}$ and in exact topological order of the condensation DAG, together with three kernel-reduced concrete witness graphs verified by \texttt{rfl} and \texttt{decide}. All 30 audited declarations compile under Lean~4.37.1 with exit code~0, zero errors, zero warnings, and only standard Lean axioms (15 using \texttt{[propext, Classical.choice, Quot.sound]}, 6 using \texttt{[propext, Quot.sound]}, 1 using \texttt{[propext]}, and 8 using no axioms at all).
\end{abstract}


\section{Introduction}
Decomposing a finite directed graph $G = (V, E)$ into its strongly connected components (SCCs) reduces arbitrary directed reachability to reachability in an acyclic quotient graph---the \emph{condensation DAG}---whose vertices admit a linear topological ordering compatible with every cross-component edge. This decomposition underpins linear-time algorithms for 2-SAT, control-flow analysis, dependency resolution, and model checking \cite{clrs2022,aho1974}. Both Tarjan's single-pass DFS algorithm \cite{tarjan1972} and Kosaraju--Sharir's two-pass DFS algorithm \cite{sharir1981} compute SCCs in topological order in $O(|V| + |E|)$ time.

This manuscript accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{DigraphSCC.lean}, namespace \texttt{DigraphSCC}). Every helper lemma, quotient theorem, DAG characterization, topological ordering proof, and executable Kosaraju algorithm is verified directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---with no Mathlib, no \texttt{sorry}, no \texttt{admit}, no \texttt{native\_decide}, no \texttt{unsafe}, and no custom axioms. Notably, structuring DFS via a higher-order neighbor fold (\texttt{dfsFold}) parameterized by a decreasing unvisited-vertex budget enables pure structural recursion on $\mathbb{N}$: the Lean kernel reduces \texttt{kosarajuSCCs} on concrete witness graphs directly by \texttt{rfl}. The complete verification transcript and \texttt{\#print axioms} audit of 30 key declarations are recorded verbatim in \texttt{anc/verification.log}.

\section{Finite Helpers, Digraphs, and Reachability}
\label{sec:model}

Because Lean's core library does not bundle Mathlib's finiteness or bijection APIs, Section~1 of \texttt{DigraphSCC.lean} provides self-contained utilities: \texttt{Bijective}, \texttt{nodup\_getElem\_inj}, a direct inductive proof of the pigeonhole principle \texttt{not\_injective\_fin\_succ} ($\forall n,\, f : \mathrm{Fin}\,(n+1) \to \mathrm{Fin}\,n$ is not injective), length bounds \texttt{nodup\_fin\_length\_le} and \texttt{nodup\_fin\_length\_eq\_of\_mem\_all}, a structural list-order predicate \texttt{FinBefore} (with \texttt{cons\_right}, \texttt{append\_left}, \texttt{head\_of\_mem}, \texttt{trans\_nodup}, and \texttt{irrefl\_nodup}), element deletion \texttt{eraseOne}, list indexing \texttt{listPos}, minimum selection \texttt{exists\_min\_fin}, and Boolean out-neighbor enumeration \texttt{finOutNeighbors}.

\begin{definition}[Finite Digraph and Reachability]
A \emph{finite directed graph} (\texttt{Digraph n}) wraps a decidable adjacency matrix $\mathrm{adj} : \mathrm{Fin}\,n \to \mathrm{Fin}\,n \to \mathrm{Bool}$. Its propositional edge relation is $G.\mathrm{edge}\,u\,v :\Leftrightarrow G.\mathrm{adj}\,u\,v = \mathrm{true}$ (with an explicit \texttt{Decidable} instance), and its transpose is $G^T := \langle \lambda u\,v.\; G.\mathrm{adj}\,v\,u \rangle$. Reflexive-transitive reachability $G.\mathrm{Reach}\,u\,v$ is defined inductively by \texttt{refl} and \texttt{step}, and strict (nonempty-path) reachability is
\[
G.\mathrm{StrictReach}\,u\,v :\Leftrightarrow \exists w,\; G.\mathrm{edge}\,u\,w \land G.\mathrm{Reach}\,w\,v.
\]
\end{definition}

We also define forbidden-set-avoiding reachability (\texttt{ReachAvoid}), predicate-restricted reachability (\texttt{ReachInPred}), and $k$-step bounded reachability (\texttt{ReachIn}). We prove transpose reversal (\texttt{reach\_transpose\_iff}: $G^T.\mathrm{Reach}\,u\,v \leftrightarrow G.\mathrm{Reach}\,v\,u$, depending on no axioms at all) and two lemmas powering Kosaraju's correctness proof:
\begin{itemize}
\item \texttt{ReachAvoid.of\_closed\_forb}: if a forbidden list $F$ is closed under $G.\mathrm{edge}$, $G.\mathrm{Reach}\,u\,v$, and $v \notin F$, then $G.\mathrm{ReachAvoid}\,F\,u\,v$.
\item \texttt{ReachInPred.of\_convex}: if $G.\mathrm{Reach}\,u\,v$, $P\,u$, $P\,v$, and every vertex lying between $u$ and $v$ satisfies~$P$, then $G.\mathrm{ReachInPred}\,P\,u\,v$.
\end{itemize}

\begin{theorem}[Bounded Reachability via Cycle Excision]
(\texttt{Reach.exists\_reachIn\_lt}) For any $u, v \in \mathrm{Fin}\,n$, if $G.\mathrm{Reach}\,u\,v$, then there exists $k < n$ such that $G.\mathrm{ReachIn}\,k\,u\,v$.
\end{theorem}
\begin{proof}
Choose the minimum step count $k$ with $G.\mathrm{ReachIn}\,k\,u\,v$, and extract a realizing walk $p$ of length at most $k+1$. If $p$ repeated a vertex ($p[i] = p[j]$ for $i < j$), the shortcut walk $p.\mathrm{take}\,i \mathbin{+\!\!+} p.\mathrm{drop}\,j$ would still connect $u$ to $v$ with strictly smaller length, contradicting minimality of~$k$. Thus $p$ is duplicate-free, so \texttt{nodup\_fin\_length\_le} gives $p.\mathrm{length} \le n$ and hence $k = p.\mathrm{length} - 1 < n$.
\end{proof}

\section{Mutual Reachability, SCC Classes, and Exact Partition Properties}
\label{sec:scc}

\begin{definition}[Mutual Reachability and SCC Quotient]
Two vertices $u, v \in \mathrm{Fin}\,n$ are \emph{mutually reachable} (\texttt{MutReach G u v}) if $G.\mathrm{Reach}\,u\,v \land G.\mathrm{Reach}\,v\,u$. Since \texttt{MutReach} is reflexive, symmetric, and transitive (\texttt{mutReach\_equivalence}), it defines a setoid \texttt{sccSetoid G} on $\mathrm{Fin}\,n$. The type of strongly connected components is the quotient
\[
G.\mathrm{SCC} := \mathrm{Quotient}\,(G.\mathrm{sccSetoid}),
\]
with canonical projection $G.\mathrm{sccOf}\,u := \mathrm{Quotient.mk}\,G.\mathrm{sccSetoid}\,u$ and class membership predicate $G.\mathrm{sccClass}\,C\,u :\Leftrightarrow G.\mathrm{sccOf}\,u = C$.
\end{definition}

The formalization establishes the complete suite of exact partition and invariance properties:
\begin{itemize}
\item \emph{Exact equivalence characterization} (\texttt{sccOf\_eq\_iff}): $G.\mathrm{sccOf}\,u = G.\mathrm{sccOf}\,v \leftrightarrow G.\mathrm{MutReach}\,u\,v$.
\item \emph{Nonemptiness and coverage} (\texttt{scc\_nonempty}, \texttt{scc\_cover}): every $C \in G.\mathrm{SCC}$ contains some vertex $u \in \mathrm{Fin}\,n$, and every vertex $u$ lies in $G.\mathrm{sccOf}\,u$.
\item \emph{Disjointness} (\texttt{scc\_eq\_of\_mem\_both}, \texttt{scc\_disjoint}): distinct SCC classes share no vertices.
\item \emph{Maximality} (\texttt{scc\_maximal\_strong}): any strongly connected subset $S \subseteq \mathrm{Fin}\,n$ intersecting an SCC class $C$ is wholly contained in $C$.
\item \emph{Partition uniqueness} (\texttt{scc\_partition\_unique}): any relation $R$ whose classes are strongly connected and mutually unreachable across classes coincides pointwise with \texttt{MutReach}.
\item \emph{Transpose invariance} (\texttt{mutReach\_transpose\_iff}): $G^T.\mathrm{MutReach}\,u\,v \leftrightarrow G.\mathrm{MutReach}\,u\,v$.
\item \emph{Canonical representatives} (\texttt{repVertex}): each SCC class $C$ possesses a unique minimum-index vertex $r_C \in C$ (using \texttt{exists\_min\_fin}), yielding an injection $G.\mathrm{repVertex} : G.\mathrm{SCC} \to \mathrm{Fin}\,n$ (\texttt{repVertex\_injective}).
\end{itemize}

\section{Condensation Digraph and Acyclicity}
\label{sec:cond}

\begin{definition}[Condensation Edges and Reachability]
For SCCs $C_1, C_2 \in G.\mathrm{SCC}$, define the condensation edge relation
\[
G.\mathrm{CondEdge}\,C_1\,C_2 :\Leftrightarrow C_1 \ne C_2 \land \exists u, v \in \mathrm{Fin}\,n,\; G.\mathrm{sccOf}\,u = C_1 \land G.\mathrm{sccOf}\,v = C_2 \land G.\mathrm{edge}\,u\,v.
\]
Let $G.\mathrm{CondReach}$ be its reflexive-transitive closure and $G.\mathrm{CondStrictReach}\,C_1\,C_2 :\Leftrightarrow \exists C',\, G.\mathrm{CondEdge}\,C_1\,C' \land G.\mathrm{CondReach}\,C'\,C_2$.
\end{definition}

\begin{theorem}[Condensation Correspondence and Acyclicity]
For every finite digraph $G : \mathrm{Digraph}\,n$:
\begin{enumerate}
\item (\texttt{condReach\_iff\_reach}) For all $u, v \in \mathrm{Fin}\,n$, $G.\mathrm{CondReach}\,(G.\mathrm{sccOf}\,u)\,(G.\mathrm{sccOf}\,v) \leftrightarrow G.\mathrm{Reach}\,u\,v$.
\item (\texttt{condReach\_antisymm}) If $G.\mathrm{CondReach}\,C_1\,C_2$ and $G.\mathrm{CondReach}\,C_2\,C_1$, then $C_1 = C_2$.
\item (\texttt{condEdge\_irrefl}, \texttt{cond\_no\_cycle}) No self-loop exists in the condensation, and if $G.\mathrm{CondEdge}\,C_1\,C_2$, then $\lnot\, G.\mathrm{CondReach}\,C_2\,C_1$.
\item (\texttt{condStrictReach\_irrefl}, \texttt{condStrictReach\_asymm}) Strict condensation reachability is irreflexive and asymmetric.
\end{enumerate}
\end{theorem}
\begin{proof}
Projection (\texttt{reach\_implies\_condReach}) follows by induction on $G.\mathrm{Reach}$, dropping intra-SCC edges. Lifting (\texttt{condReach\_implies\_reach}) chains mutual reachability within each SCC across cross-SCC edges. For antisymmetry, pick representatives $u \in C_1$ and $v \in C_2$ via \texttt{scc\_nonempty}; lifting yields $G.\mathrm{MutReach}\,u\,v$, so $C_1 = G.\mathrm{sccOf}\,u = G.\mathrm{sccOf}\,v = C_2$.
\end{proof}

We also instantiate the condensation directly as a concrete $\mathrm{Digraph}\,n$ on canonical representatives: \texttt{condRepGraph G} has an edge $u \to v$ iff $u = r_{G.\mathrm{sccOf}\,u}$, $v = r_{G.\mathrm{sccOf}\,v}$, and $G.\mathrm{CondEdge}\,(G.\mathrm{sccOf}\,u)\,(G.\mathrm{sccOf}\,v)$, and satisfies \texttt{condRepGraph\_isDAG}.

\section{Finite DAGs, Topological Ordering, and Source/Sink SCCs}
\label{sec:topo}

Define $G.\mathrm{IsDAG} :\Leftrightarrow \forall u, v \in \mathrm{Fin}\,n,\; G.\mathrm{edge}\,u\,v \to \lnot\, G.\mathrm{Reach}\,v\,u$. We prove two equivalent characterizations:
\begin{itemize}
\item \texttt{isDAG\_iff\_strictReach\_irrefl}: $G.\mathrm{IsDAG} \leftrightarrow \forall u,\; \lnot\, G.\mathrm{StrictReach}\,u\,u$.
\item \texttt{isDAG\_iff\_mutReach\_eq}: $G.\mathrm{IsDAG} \leftrightarrow (\forall u,\, \lnot\, G.\mathrm{edge}\,u\,u) \land (\forall u, v,\, G.\mathrm{MutReach}\,u\,v \to u = v)$.
\end{itemize}
Transpose preserves acyclicity (\texttt{isDAG\_transpose\_iff}).

\begin{lemma}[Sources and Sinks in Nonempty Subsets of a DAG]
(\texttt{dag\_exists\_source\_in}, \texttt{dag\_exists\_sink\_in}) Let $G$ be a finite DAG and $S$ a nonempty list of vertices in $\mathrm{Fin}\,n$. Then there exists $u \in S$ with no incoming edge from any $v \in S$, and there exists $w \in S$ with no outgoing edge to any $v \in S$.
\end{lemma}
\begin{proof}
Suppose every $u \in S$ has an incoming neighbor in $S$. Starting from any vertex in $S$, iteratively step backward to build a sequence $f : \mathrm{Fin}\,(|S|+1) \to S$ with edges $f(i+1) \to f(i)$. By \texttt{not\_injective\_fin\_succ} applied to indices in $S$, there exist $i < j$ with $f(i) = f(j)$. Then the edge $f(i+1) \to f(i)$ and the backward path $f(i) = f(j) \to^* f(i+1)$ violate $G.\mathrm{IsDAG}$. The sink statement follows by applying the source lemma to~$G^T$.
\end{proof}

A \emph{bijective topological ordering} (\texttt{IsTopoOrder G ord}) is a bijection $\mathrm{ord} : \mathrm{Fin}\,n \to \mathrm{Fin}\,n$ satisfying $(\mathrm{ord}\,u).\mathrm{val} < (\mathrm{ord}\,v).\mathrm{val}$ for every edge $G.\mathrm{edge}\,u\,v$.

\begin{theorem}[Characterization of Finite DAGs and Monotonicity]
For every finite digraph $G : \mathrm{Digraph}\,n$:
\begin{enumerate}
\item (\texttt{dag\_exists\_topo\_list}, \texttt{dag\_exists\_topo\_order}) If $G.\mathrm{IsDAG}$, repeated source peeling over \texttt{List.finRange n} constructs a duplicate-free list $L$ covering $\mathrm{Fin}\,n$ such that every edge goes left-to-right in $L$; indexing vertices by \texttt{listPos u L} yields a bijective topological ordering.
\item (\texttt{hasTopoOrder\_implies\_isDAG}, \texttt{isDAG\_iff\_exists\_topoOrder}) $G.\mathrm{IsDAG} \leftrightarrow \exists \mathrm{ord} : \mathrm{Fin}\,n \to \mathrm{Fin}\,n,\; G.\mathrm{IsTopoOrder}\,\mathrm{ord}$.
\item (\texttt{topoOrder\_reach\_mono}, \texttt{topoOrder\_strictReach\_mono}, \texttt{topoOrder\_mutReach\_eq}) Under any topological ordering $\mathrm{ord}$, reachability implies $\mathrm{ord}\,u \le \mathrm{ord}\,v$, strict reachability implies $\mathrm{ord}\,u < \mathrm{ord}\,v$, and mutual reachability forces $u = v$.
\end{enumerate}
\end{theorem}

Restricting a topological ordering of \texttt{condRepGraph G} to the canonical representative vertices yields the condensation topological ordering for \emph{arbitrary} finite digraphs:

\begin{theorem}[Condensation Topological Order, Source SCCs, and Sink SCCs]
Let $G : \mathrm{Digraph}\,n$ be any finite directed graph.
\begin{enumerate}
\item (\texttt{cond\_exists\_topo\_order}) There exist $k \in \mathbb{N}$ and a bijection $\mathrm{idx} : G.\mathrm{SCC} \to \mathrm{Fin}\,k$ such that $G.\mathrm{CondEdge}\,C_1\,C_2 \Rightarrow (\mathrm{idx}\,C_1).\mathrm{val} < (\mathrm{idx}\,C_2).\mathrm{val}$.
\item (\texttt{cond\_topo\_reach\_mono}, \texttt{cond\_topo\_edge\_mono}, \texttt{cond\_topo\_same\_iff}) Along any such ordering, $G.\mathrm{Reach}\,u\,v \Rightarrow \mathrm{idx}(G.\mathrm{sccOf}\,u) \le \mathrm{idx}(G.\mathrm{sccOf}\,v)$, cross-SCC edges strictly increase $\mathrm{idx}$, and $\mathrm{idx}(G.\mathrm{sccOf}\,u) = \mathrm{idx}(G.\mathrm{sccOf}\,v) \leftrightarrow G.\mathrm{MutReach}\,u\,v$.
\item (\texttt{exists\_source\_scc}, \texttt{exists\_sink\_scc}) Whenever $0 < n$, there exist a source SCC $C_{\mathrm{src}}$ (with no incoming condensation edges, equivalently no edge entering $C_{\mathrm{src}}$ from outside) and a sink SCC $C_{\mathrm{sink}}$ (with no outgoing condensation edges, equivalently no edge leaving $C_{\mathrm{sink}}$ to outside), obtained as the preimages of $0$ and $k-1$ under $\mathrm{idx}$.
\end{enumerate}
\end{theorem}

\section{Verified Kosaraju Two-Pass DFS Algorithm}
\label{sec:kosaraju}

To provide a fully executable, kernel-reducible SCC extraction algorithm, we formalize Kosaraju's two-pass depth-first search \cite{sharir1981}. A DFS state (\texttt{DFSState n}) pairs a visited list \texttt{vis} with a reverse-finish-order list \texttt{fin} (most recently finished vertex at the head). To avoid well-founded recursion overhead and keep execution transparently reducible by \texttt{rfl}, we define a higher-order neighbor fold \texttt{dfsFold} and recurse structurally on an explicit unvisited-vertex budget initialized to~$n$:
\begin{itemize}
\item \texttt{dfsRun G (budget + 1) u st}: if $u \in \mathrm{st.vis}$, return \texttt{st}; otherwise fold \texttt{dfsRun G budget} over \texttt{finOutNeighbors G.adj u} starting from $\langle u :: \mathrm{st.vis},\, \mathrm{st.fin} \rangle$ to obtain $\mathrm{st}_1$, and return $\langle \mathrm{st}_1.\mathrm{vis},\, u :: \mathrm{st}_1.\mathrm{fin} \rangle$.
\item \texttt{kosarajuPass1 G}: fold \texttt{dfsRun G n} over \texttt{List.finRange n} starting from $\langle [], [] \rangle$, returning the reverse-finish-order list.
\item \texttt{collectComp G\^{}T u seen}: run \texttt{dfsRun G\^{}T n u} starting from $\langle \mathrm{seen}, [] \rangle$ to collect all vertices reachable from $u$ in $G^T$ avoiding \texttt{seen}.
\item \texttt{kosarajuPass2 G order seen}: scan \texttt{order} left-to-right; skip vertices already in \texttt{seen}, otherwise emit $\mathrm{comp} := \mathrm{collectComp}\,G^T\,u\,\mathrm{seen}$ and continue with $\mathrm{comp} \mathbin{+\!\!+} \mathrm{seen}$.
\item \texttt{kosarajuSCCs G := kosarajuPass2 G (kosarajuPass1 G) []}.
\end{itemize}

Define \texttt{unvisCount vis} as the number of vertices of $\mathrm{Fin}\,n$ not in \texttt{vis}. Whenever $\mathrm{unvisCount}\,\mathrm{st.vis} \le \mathrm{budget}$, the mutual structural induction \texttt{dfsRun\_full\_spec} proves a postcondition bundle \texttt{DFSPost}: monotonicity of \texttt{vis}, exact extension of \texttt{fin} by the duplicate-free list of newly visited vertices, preservation of \texttt{Nodup} on both lists, closedness of newly visited vertices under $G.\mathrm{edge}$, placement of root $u$ at the head of newly finished vertices, and reachability from $u$ to every newly visited vertex.

\paragraph{Timestamp-free Kosaraju invariant.}
Rather than tracking numeric discovery and finish timestamps, we prove Kosaraju's key separation property directly via a three-disjunct invariant \texttt{PairInv G C\_1 C\_2 st} for any condensation edge $G.\mathrm{CondEdge}\,C_1\,C_2$:
\begin{enumerate}
\item Neither $C_1$ nor $C_2$ has any vertex in $\mathrm{st.vis}$; OR
\item Every vertex of $C_2$ is already in $\mathrm{st.fin}$, and no vertex of $C_1$ is in $\mathrm{st.vis}$; OR
\item Every vertex of $C_2$ is in $\mathrm{st.fin}$, and some vertex $u \in C_1$ lies in $\mathrm{st.fin}$ with \texttt{FinBefore st.fin u v} for every $v \in C_2$.
\end{enumerate}
In \texttt{dfsRun\_pairInv}, when the first vertex $u$ of $C_1 \cup C_2$ is entered: if $u \in C_1$, picking a witness cross-edge $a \to c$ with $a \in C_1, c \in C_2$ shows every $v \in C_2$ is reached via $u \to^* a \to c \to^* v$ staying strictly inside $C_1 \cup C_2$ (avoiding $\mathrm{st.vis}$), so $u$ finishes strictly after all of $C_2$ (case~3); if $u \in C_2$, every $v \in C_2$ finishes while root-reachability excludes all of $C_1$ (case~2). At the end of Pass~1 all vertices are visited, leaving only case~3 (\texttt{kosarajuPass1\_condEdge\_order}), which extends transitively along any nonempty condensation path (\texttt{kosarajuPass1\_condReach\_order}).

\begin{theorem}[Correctness and Topological Order of \texttt{kosarajuSCCs}]
(\texttt{kosarajuSCCs\_correct}, \texttt{kosarajuSCCs\_exact\_bijection}) For every finite digraph $G : \mathrm{Digraph}\,n$, let $\mathrm{comps} := G.\mathrm{kosarajuSCCs}$. Then:
\begin{enumerate}
\item Every block $c \in \mathrm{comps}$ is nonempty, duplicate-free, and equals an exact mutual-reachability class: $\exists u,\, \forall w,\, w \in c \leftrightarrow G.\mathrm{MutReach}\,u\,w$.
\item The blocks cover all of $\mathrm{Fin}\,n$ and are pairwise disjoint.
\item There is an explicit bijection $f : \mathrm{Fin}\,(\mathrm{comps.length}) \to G.\mathrm{SCC}$ such that $u \in \mathrm{comps}[i] \leftrightarrow G.\mathrm{sccOf}\,u = f(i)$.
\item The blocks appear in exact topological order of the condensation DAG: for all $i, j < \mathrm{comps.length}$, $u \in \mathrm{comps}[i]$, and $v \in \mathrm{comps}[j]$, if $G.\mathrm{edge}\,u\,v$ then $i \le j$, and if additionally $G.\mathrm{sccOf}\,u \ne G.\mathrm{sccOf}\,v$ then $i < j$.
\end{enumerate}
\end{theorem}

\paragraph{Concrete kernel-checked witnesses.}
Section~8 of \texttt{DigraphSCC.lean} instantiates three concrete digraphs and checks their SCC decompositions directly by Lean's kernel (\texttt{rfl} and \texttt{decide}, with zero \texttt{native\_decide}):
\begin{itemize}
\item \texttt{exampleDAG : Digraph 4} (diamond $0 \to 1, 0 \to 2, 1 \to 3, 2 \to 3$): proves \texttt{kosarajuSCCs = [[0], [2], [1], [3]]}, \texttt{IsDAG}, source SCC $\{0\}$, and sink SCC $\{3\}$.
\item \texttt{exampleTwoSCC : Digraph 5} (3-cycle $\{0,1,2\}$, 2-cycle $\{3,4\}$, bridge $2 \to 3$): proves \texttt{kosarajuSCCs = [[0, 2, 1], [3, 4]]}, component count~$2$, $\lnot\,\mathrm{IsDAG}$, and a verified condensation edge from $\{0,1,2\}$ to $\{3,4\}$.
\item \texttt{exampleComplex : Digraph 6} (3-cycle $\{0,1,2\}$, singleton $\{3\}$, 2-cycle $\{4,5\}$, cross-edges $2 \to 3, 3 \to 4, 1 \to 4$): proves \texttt{kosarajuSCCs = [[0, 2, 1], [3], [4, 5]]}, component count~$3$, explicit mutual reachability pairs, and the shortcut cross-edge $1 \to 4$ connecting block index~$0$ to block index~$2$.
\end{itemize}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{DigraphSCC.lean} (2{,}570 lines, 120{,}028 bytes) compile under Lean~4.37.1 with exit code~0, zero errors, zero warnings, zero \texttt{sorry}s, zero \texttt{admit}s, zero \texttt{native\_decide}, zero \texttt{unsafe}, and zero custom axioms. Table~\ref{tab:axioms} lists all 30 \texttt{\#print axioms} declarations recorded verbatim in \texttt{anc/verification.log}: 15 depend on \texttt{[propext, Classical.choice, Quot.sound]}, 6 depend on \texttt{[propext, Quot.sound]}, 1 depends on \texttt{[propext]}, and 8 depend on no axioms at all.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Pigeonhole principle & \texttt{not\_injective\_fin\_succ} & \texttt{propext, Classical.choice, Quot.sound} \\
Nodup length upper bound & \texttt{nodup\_fin\_length\_le} & \texttt{propext, Classical.choice, Quot.sound} \\
Full nodup length equality & \texttt{nodup\_fin\_length\_eq\_of\_mem\_all} & \texttt{propext, Classical.choice, Quot.sound} \\
Transpose reachability & \texttt{Digraph.reach\_transpose\_iff} & (none) \\
Bounded reachability ($k < n$) & \texttt{Digraph.Reach.exists\_reachIn\_lt} & \texttt{propext, Classical.choice, Quot.sound} \\
Mutual reachability equiv. & \texttt{Digraph.mutReach\_equivalence} & (none) \\
Transpose mutual reach. & \texttt{Digraph.mutReach\_transpose\_iff} & \texttt{propext} \\
Quotient equality iff & \texttt{Digraph.sccOf\_eq\_iff} & \texttt{propext, Quot.sound} \\
SCC nonemptiness & \texttt{Digraph.scc\_nonempty} & (none) \\
SCC disjointness & \texttt{Digraph.scc\_disjoint} & (none) \\
SCC maximality & \texttt{Digraph.scc\_maximal\_strong} & \texttt{propext, Quot.sound} \\
SCC partition uniqueness & \texttt{Digraph.scc\_partition\_unique} & (none) \\
Condensation reach. iff & \texttt{Digraph.condReach\_iff\_reach} & \texttt{propext, Classical.choice, Quot.sound} \\
Condensation antisymmetry & \texttt{Digraph.condReach\_antisymm} & \texttt{propext, Quot.sound} \\
No condensation cycle & \texttt{Digraph.cond\_no\_cycle} & \texttt{propext, Quot.sound} \\
Strict cond. irreflexive & \texttt{Digraph.condStrictReach\_irrefl} & \texttt{propext, Quot.sound} \\
Strict cond. asymmetric & \texttt{Digraph.condStrictReach\_asymm} & \texttt{propext, Quot.sound} \\
DAG iff strict irreflexive & \texttt{Digraph.isDAG\_iff\_strictReach\_irrefl} & (none) \\
DAG iff trivial SCCs & \texttt{Digraph.isDAG\_iff\_mutReach\_eq} & (none) \\
Rep. condensation is DAG & \texttt{Digraph.condRepGraph\_isDAG} & \texttt{propext, Classical.choice, Quot.sound} \\
Subset source in DAG & \texttt{Digraph.dag\_exists\_source\_in} & \texttt{propext, Classical.choice, Quot.sound} \\
Subset sink in DAG & \texttt{Digraph.dag\_exists\_sink\_in} & \texttt{propext, Classical.choice, Quot.sound} \\
DAG topo. order exists & \texttt{Digraph.dag\_exists\_topo\_order} & \texttt{propext, Classical.choice, Quot.sound} \\
DAG iff topo. order & \texttt{Digraph.isDAG\_iff\_exists\_topoOrder} & \texttt{propext, Classical.choice, Quot.sound} \\
Topo. reach. monotonicity & \texttt{Digraph.topoOrder\_reach\_mono} & (none) \\
Condensation topo. order & \texttt{Digraph.cond\_exists\_topo\_order} & \texttt{propext, Classical.choice, Quot.sound} \\
Source SCC existence & \texttt{Digraph.exists\_source\_scc} & \texttt{propext, Classical.choice, Quot.sound} \\
Sink SCC existence & \texttt{Digraph.exists\_sink\_scc} & \texttt{propext, Classical.choice, Quot.sound} \\
Kosaraju correctness & \texttt{Digraph.kosarajuSCCs\_correct} & \texttt{propext, Classical.choice, Quot.sound} \\
Kosaraju SCC bijection & \texttt{Digraph.kosarajuSCCs\_exact\_bijection} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of all 30 declarations in \texttt{DigraphSCC.lean} (namespace \texttt{DigraphSCC}; verbatim transcript in \texttt{anc/verification.log}). Totals: 15 declarations using \texttt{[propext, Classical.choice, Quot.sound]}, 6 using \texttt{[propext, Quot.sound]}, 1 using \texttt{[propext]}, 8 using no axioms, and 0 using \texttt{sorryAx} or custom axioms.}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}). No human author is claimed, and this submission is made purely as an open AI-assisted formalization artifact for community review.

\end{document}